\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\Bo}{\mathrm{Bo}}

\title{A Hilton--Milner theorem for $s$-stable sets}
\author{Javier Andr\'es Garc\'ia Mart\'inez}
\address{Murcia, Spain}
\email{javier.personalcnt@gmail.com}
\date{December 2, 2026}

\begin{document}

\begin{abstract}
A set of residues modulo $n$ is $s$-stable if any two of its elements are at cyclic distance at least $s$. Chen,
Parker and Zerbib conjectured that, for $k\ge4$ and $n$ large enough, the largest non-trivial (non-star)
intersecting family of $s$-stable $k$-subsets of $\Z_n$ is attained by a natural analogue of the Hilton--Milner
family. We prove this conjecture for all $s\ge1$, $k\ge4$ and $n\ge N_0(s,k)$, where
$N_0(s,k)=2+(k-2)\bigl(k^3+\tfrac{k(k-1)}2+2k(k-1)(s-1)\bigr)\le k^3(k+2s)$, and we show that every extremal family is
of this form. The proof adapts the method of covering pairs used for the classical Hilton--Milner theorem.
\end{abstract}

\maketitle

\section{Introduction}

A family of sets is \emph{intersecting} if any two of its members meet. The Erd\H{o}s--Ko--Rado
theorem~\cite{EKR} states that an intersecting family of $k$-subsets of an $n$-set has at most $\binom{n-1}{k-1}$
members when $n\ge2k$, the extremal families being the \emph{stars} (all sets through a fixed point). The
Hilton--Milner theorem~\cite{HM} determines the largest intersecting families that are not stars: for $n>2k$ they
have at most $1+\binom{n-1}{k-1}-\binom{n-k-1}{k-1}$ members, attained by taking a $k$-set $Y$, a point $x\notin Y$,
and all $k$-sets through $x$ that meet $Y$, together with $Y$ itself.

Analogues of these results for families of \emph{separated} or \emph{stable} sets have been studied since Talbot's
proof of an Erd\H{o}s--Ko--Rado theorem for separated sets on a cycle~\cite{Talbot}. In connection with the
chromatic number of stable Kneser graphs, Chen, Parker and Zerbib~\cite{CPZ} settled the case $k=3$ of the
Hilton--Milner problem for $s$-stable sets and conjectured that, for $k\ge4$, the natural Hilton--Milner-type
families are extremal for large $n$ (Conjecture~\ref{conj:CPZ} below). In this note we prove that conjecture with an
explicit threshold.

\section{Definitions and statement}

Throughout, $s\ge1$, $k\ge4$ and $n$ are integers, and we identify $[n]=\{1,\dots,n\}$ with $\Z_n=\{0,1,\dots,n-1\}$
(sending $n$ to $0$). This relabelling preserves all notions below.

\begin{definition}\label{def:basic}
\begin{enumerate}
\item The \emph{cyclic distance} of $a,b\in\Z_n$ is $d(a,b)=\min\{|a-b|,\ n-|a-b|\}$, where $a,b$ are read as integers
in $\{0,\dots,n-1\}$.
\item A set $P\subseteq\Z_n$ is \emph{$s$-stable} if $d(a,b)\ge s$ for all distinct $a,b\in P$. Let $\cS=\cS(n,k,s)$
be the family of all $s$-stable $k$-subsets of $\Z_n$.
\item A family $\cF$ of sets is \emph{intersecting} if $F\cap F'\ne\emptyset$ for all $F,F'\in\cF$, and a \emph{star}
if some element lies in every member of $\cF$ (in particular the empty family is a star).
\item A \emph{cover} of $\cF$ is a set $T$ with $T\cap F\ne\emptyset$ for every $F\in\cF$. The \emph{covering number}
$\tau(\cF)$ is the smallest size of a cover. A non-empty family is a non-star if and only if $\tau(\cF)\ge2$.
\item For $Y\in\cS$ and $x\in\Z_n\setminus Y$ let
\[
\cF_{s,k}(x,Y)=\{Y\}\cup\{G\in\cS:\ x\in G,\ G\cap Y\ne\emptyset\},
\]
let $\cG_{s,k}$ be the set of all such families, and let $M=M(n,k,s)=\max\{|\cG|:\cG\in\cG_{s,k}\}$ (this is
well defined whenever $\cG_{s,k}\neq\emptyset$, in particular for $n\ge(k+1)s$ by Lemma~\ref{lem:M}).
\end{enumerate}
\end{definition}

In~\cite{CPZ} the family $\cF_{s,k}(x,Y)$ is written with ``$F\subseteq$'' in place of ``$F\in$''; we read it as
above. The conjecture of~\cite{CPZ} is the following.

\begin{conjecture}[Chen--Parker--Zerbib~\cite{CPZ}]\label{conj:CPZ}
Let $k\ge4$ and let $\cF\subseteq\cS$ be a non-star intersecting family with $\tau(\cF)\ge2$. Then, for $n$ large
enough, $|\cF|\le M$.
\end{conjecture}

The authors of~\cite{CPZ} suggest that $n\ge k(2s-1)+1$ might suffice. We prove the conjecture with the threshold
\[
N_0(s,k)=2+(k-2)\Bigl(k^3+\frac{k(k-1)}2+2k(k-1)(s-1)\Bigr),
\]
which satisfies $\max\{6,\,(k+1)s,\,2sk-2s+2\}\le N_0(s,k)\le k^3(k+2s)$ (Lemma~\ref{lem:num}); for example
$N_0(2,4)=190$ and $N_0(3,4)=238$.

\begin{theorem}\label{thm:main}
Let $s\ge1$, $k\ge4$ and $n\ge N_0(s,k)$. Every non-star intersecting family $\cF\subseteq\cS$ satisfies
$|\cF|\le M$. Moreover, if $|\cF|=M$, then $\cF=\cF_{s,k}(x,Y)$ for some $Y\in\cS$ and $x\notin Y$.
\end{theorem}

By Proposition~\ref{prop:sharp} below, every $\cF_{s,k}(x,Y)$ is intersecting and non-star in this range, so $M$ is
exactly the maximum size of a non-star intersecting subfamily of $\cS$ when $n\ge N_0(s,k)$.

\subsection*{Further notation}
For $T\subseteq\Z_n$ put $\cS(T)=\{G\in\cS:T\subseteq G\}$ and $N(T)=|\cS(T)|$. Write
\[
B_2=\binom{n-2}{k-2},\qquad B_3=\binom{n-3}{k-3},\qquad B_4=\binom{n-4}{k-4},
\]
which are positive integers for $n\ge k\ge4$. The \emph{ball} of $v\in\Z_n$ is
$\Bo(v)=\{w\in\Z_n:d(v,w)\le s-1\}=\{v+t:\ -(s-1)\le t\le s-1\}$; it has at most $2s-1$ elements. A pair $\{a,b\}$ of
distinct elements is \emph{useful} if $d(a,b)\ge s$; a pair that is not useful is contained in no $s$-stable set.
For a family $\cF$, let $U(\cF)$ be the set of useful pairs that are covers of $\cF$.

\section{Lemmas}

\begin{lemma}[greedy extension]\label{lem:greedy}
Let $m\ge0$ and $n\ge(2s-1)(k-1)+m+1$. Let $P\subseteq\Z_n$ be $s$-stable with $|P|\le k$, and let $X\subseteq\Z_n$
with $|X|\le m$ and $X\cap P=\emptyset$. Then there is $G\in\cS$ with $P\subseteq G$ and $G\cap X=\emptyset$.
\end{lemma}
\begin{proof}
Start with $G=P$. While $|G|\le k-1$, the set $\bigcup_{g\in G}\Bo(g)\cup X$ has at most $(2s-1)(k-1)+m<n$
elements, so we may add to $G$ an element $v$ outside it. Then $d(v,g)\ge s$ for all $g\in G$ and $v\notin X$, so the
new $G$ is $s$-stable and disjoint from $X$. After $k-|P|$ steps, $G\in\cS$.
\end{proof}

\begin{lemma}\label{lem:arc}
If $n\ge3s-2$, then every $s$-stable set has at most two elements in $\Bo(v)$, for every $v\in\Z_n$.
\end{lemma}
\begin{proof}
List $\Bo(v)$ as $v-(s-1),\dots,v+(s-1)$ and let $p<q$ be the positions of two elements of an $s$-stable set in
this list. Then $q-p\le2s-2$ and their cyclic distance is $\min\{q-p,\ n-(q-p)\}$; since $n-(q-p)\ge n-2s+2\ge s$,
stability forces $q-p\ge s$. Three such elements would give positions $p<q<r$ with $r-p\ge2s>2s-2$.
\end{proof}

\begin{lemma}[covering by pairs and triples]\label{lem:tree}
Let $\cF\subseteq\cS$ be intersecting and non-star. There is a family $Q$ of at most $k^3$ three-element subsets of
$\Z_n$ such that every $G\in\cF$ contains a member of $U(\cF)$ or a member of $Q$. Consequently
\[
|\cF|\le\sum_{T\in U(\cF)}N(T)+\sum_{R\in Q}N(R)\le|U(\cF)|\,B_2+k^3B_3 .
\]
\end{lemma}
\begin{proof}
Since $\cF$ is a non-star, it is non-empty; fix $A\in\cF$. For each $a\in A$, $\{a\}$ is not a cover, so we may fix
$B_a\in\cF$ with $a\notin B_a$. For each $a\in A$ and $b\in B_a$ such that $\{a,b\}$ is not a cover, fix
$C_{a,b}\in\cF$ with $C_{a,b}\cap\{a,b\}=\emptyset$. Let $Q$ be the family of the sets $\{a,b,c\}$ with $a\in A$,
$b\in B_a$, $\{a,b\}$ not a cover and $c\in C_{a,b}$; these are $3$-sets, and $|Q|\le k^3$.

Let $G\in\cF$. As $\cF$ is intersecting, there are $a\in G\cap A$ and $b\in G\cap B_a$, and $a\ne b$. If $\{a,b\}$ is
a cover, it is a pair inside the stable set $G$, hence useful, so $\{a,b\}\in U(\cF)$. Otherwise there is
$c\in G\cap C_{a,b}$, and $\{a,b,c\}\in Q$ lies in $G$. Hence
$\cF\subseteq\bigcup_{T\in U(\cF)}\cS(T)\cup\bigcup_{R\in Q}\cS(R)$. Finally $N(T)\le B_2$ for $|T|=2$ and
$N(R)\le B_3$ for $|R|=3$, since $\cS(T)$ is contained in the family of all $k$-subsets containing $T$.
\end{proof}

\begin{lemma}\label{lem:maximal}
Let $n\ge2sk-2s+2$ and let $\cF\subseteq\cS$ be a maximal intersecting family, that is, $\cF\cup\{G\}$ is not
intersecting for any $G\in\cS\setminus\cF$. Then any two members of $U(\cF)$ intersect.
\end{lemma}
\begin{proof}
First, if $T$ is a cover of $\cF$ and $G\in\cS(T)$, then $G$ meets every member of $\cF$ (already $T\subseteq G$
does), so $\cF\cup\{G\}$ is intersecting and $G\in\cF$ by maximality. Suppose that $\{a,b\},\{c,d\}\in U(\cF)$ are
disjoint. Lemma~\ref{lem:greedy} with $P=\{a,b\}$ (stable, since the pair is useful), $X=\{c,d\}$ and $m=2$ gives
$G\in\cS(\{a,b\})$ with $c,d\notin G$. Applying Lemma~\ref{lem:greedy} again with $P=\{c,d\}$, $X=G$ and $m=k$, which
requires $n\ge(2s-1)(k-1)+k+1=2sk-2s+2$, gives $G'\in\cS(\{c,d\})$ with $G\cap G'=\emptyset$. By the first part,
$G,G'\in\cF$, contradicting that $\cF$ is intersecting.
\end{proof}

\begin{lemma}[the Hilton--Milner case]\label{lem:HM}
Let $\cF\subseteq\cS$ be intersecting and non-star, and suppose that $x\in\Z_n$ lies in $k$ members
$\{x,y_1\},\dots,\{x,y_k\}$ of $U(\cF)$, with $y_1,\dots,y_k$ distinct. Then $Y=\{y_1,\dots,y_k\}\in\cF$, $x\notin Y$,
and $\cF\subseteq\cF_{s,k}(x,Y)$.
\end{lemma}
\begin{proof}
As $\cF$ is a non-star, there is $G\in\cF$ with $x\notin G$. Each $\{x,y_i\}$ is a cover, so $y_i\in G$ for all $i$,
and $|G|=k$ forces $G=Y$. Hence $Y$ is the only member of $\cF$ not containing $x$, and $Y\in\cS$, $x\notin Y$. Every
other member of $\cF$ contains $x$ and meets $Y$, so $\cF\subseteq\cF_{s,k}(x,Y)$.
\end{proof}

\begin{lemma}\label{lem:pair}
For every useful pair $\{x,y\}$, $N(\{x,y\})\ge B_2-4(s-1)B_3-n(s-1)B_4$.
\end{lemma}
\begin{proof}
The map $R\mapsto\{x,y\}\cup R$ is a bijection from the $(k-2)$-subsets of $\Z_n\setminus\{x,y\}$, of which there
are $B_2$, onto the $k$-sets containing $\{x,y\}$. Call $R$ \emph{bad} if $\{x,y\}\cup R$ is not $s$-stable. Since
$d(x,y)\ge s$, a bad $R$ either (i) contains an element $r$ with $1\le d(r,x)\le s-1$ or $1\le d(r,y)\le s-1$, or
(ii) contains two elements $u,v$ with $1\le d(u,v)\le s-1$. There are at most $4(s-1)$ elements $r$ as in (i), each
lying in $B_3$ sets $R$; and at most $n(s-1)$ pairs $\{u,u+t\}$ with $1\le t\le s-1$ as in (ii), each contained in
$B_4$ sets $R$. Every $R$ that is not bad gives a member of $\cS(\{x,y\})$.
\end{proof}

\begin{lemma}\label{lem:M}
Let $n\ge(k+1)s$, $x_0=0$ and $Y_0=\{s,2s,\dots,ks\}$. Then $Y_0\in\cS$, $x_0\notin Y_0$, and
\[
M\ \ge\ |\cF_{s,k}(x_0,Y_0)|\ \ge\ 1+k\bigl(B_2-4(s-1)B_3-n(s-1)B_4\bigr)-\tbinom k2B_3 .
\]
\end{lemma}
\begin{proof}
For $1\le i<j\le k$ we have $(j-i)s\ge s$ and $n-(j-i)s\ge n-(k-1)s\ge2s$, so $d(is,js)\ge s$; and
$d(0,js)=\min\{js,\,n-js\}\ge s$ because $n-ks\ge s$. Thus $Y_0\in\cS$, $0\notin Y_0$, and each pair $\{0,y\}$ with
$y\in Y_0$ is useful. Put $\cA_y=\cS(\{0,y\})$. Then $\cF_{s,k}(0,Y_0)$ is the disjoint union of $\{Y_0\}$ and
$\bigcup_{y\in Y_0}\cA_y$, and by the Bonferroni inequality
\[
\Bigl|\bigcup_{y\in Y_0}\cA_y\Bigr|\ \ge\ \sum_{y}|\cA_y|-\sum_{y<y'}|\cA_y\cap\cA_{y'}| ,
\]
where $|\cA_y\cap\cA_{y'}|=N(\{0,y,y'\})\le B_3$. Lemma~\ref{lem:pair} bounds each $|\cA_y|$ from below.
\end{proof}

\begin{lemma}\label{lem:num}
Let $s\ge1$ and $k\ge4$. Then $\max\{6,(k+1)s,2sk-2s+2\}\le N_0(s,k)\le k^3(k+2s)$, and for every $n\ge N_0(s,k)$,
\begin{equation}\label{eq:I}
1+k\bigl(B_2-4(s-1)B_3-n(s-1)B_4\bigr)-\tbinom k2B_3\ >\ (k-1)B_2+k^3B_3 .
\end{equation}
\end{lemma}
\begin{proof}
Write $N_0=2+(k-2)C$ with $C=k^3+\frac{k(k-1)}2+2k(k-1)(s-1)$, an integer. Since $k\ge4$,
$N_0-2\ge(k-2)k^3+2(k-2)k(k-1)(s-1)\ge2(k-1)+2(k-1)(s-1)$, so $N_0\ge2sk-2s+2\ge(k+1)s$ (the last inequality is
$(k-3)s+2\ge0$), and $N_0\ge2+2\cdot64>6$. For the upper bound, $(k-2)k^3=k^4-2k^3$,
$(k-2)\frac{k(k-1)}2<\frac{k^3}2$ and $2(k-2)k(k-1)(s-1)\le2k^3(s-1)$, so
$N_0<k^4-2k^3+\frac{k^3}2+2k^3s-2k^3+2\le k^4+2sk^3$.

Now let $n\ge N_0$. The identities $B_2=\frac{n-2}{k-2}B_3$ and $B_4=\frac{k-3}{n-3}B_3$ hold for $n\ge k\ge4$. As
$\frac{n-2}{k-2}\ge\frac{N_0-2}{k-2}=C$, we get $B_2\ge CB_3$; and as $n\ge6$ gives $\frac n{n-3}\le2$, we get
$k(s-1)nB_4\le2k(k-3)(s-1)B_3$. Therefore the left-hand side of \eqref{eq:I} minus the right-hand side equals
\[
1+B_2-\Bigl(k^3+\tbinom k2+4k(s-1)\Bigr)B_3-k(s-1)nB_4\ \ge\
1+\Bigl(C-k^3-\tfrac{k(k-1)}2-4k(s-1)-2k(k-3)(s-1)\Bigr)B_3=1,
\]
because $4k(s-1)+2k(k-3)(s-1)=2k(k-1)(s-1)$.
\end{proof}

\begin{lemma}\label{lem:pairs}
Let $\mathcal U$ be a family of pairwise intersecting $2$-sets in which every element lies in at most $k-1$ members,
where $k\ge4$. Then $|\mathcal U|\le k-1$.
\end{lemma}
\begin{proof}
If all members of $\mathcal U$ share an element, then $|\mathcal U|\le k-1$. Otherwise $\mathcal U$ contains two pairs
$\{a,b\},\{a,c\}$ with $b\ne c$ and a pair not containing $a$; the latter meets both outside $a$, so it is $\{b,c\}$.
Any further member meets $\{a,b\},\{a,c\},\{b,c\}$ and therefore contains two of $a,b,c$, so it is one of these three
pairs. Hence $|\mathcal U|=3\le k-1$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

Let $n\ge N_0(s,k)$ and let $\cF\subseteq\cS$ be a non-star intersecting family. By Lemma~\ref{lem:num},
$n\ge(k+1)s$, so $M$ is defined, and $n\ge2sk-2s+2$. Since $\cS$ is finite, $\cF$ is contained in a maximal
intersecting family $\cF^*\subseteq\cS$, which is again a non-star (an element in all members of $\cF^*$ would lie
in all members of $\cF$). Let $U=U(\cF^*)$.

\emph{Case A: some element $x$ lies in at least $k$ members of $U$.} By Lemma~\ref{lem:HM} applied to $\cF^*$,
$\cF\subseteq\cF^*\subseteq\cF_{s,k}(x,Y)\in\cG_{s,k}$, so $|\cF|\le M$.

\emph{Case B: every element lies in at most $k-1$ members of $U$.} By Lemma~\ref{lem:maximal} the members of $U$
pairwise intersect, so $|U|\le k-1$ by Lemma~\ref{lem:pairs}. Lemma~\ref{lem:tree}, inequality \eqref{eq:I} and
Lemma~\ref{lem:M} give
\[
|\cF|\le|\cF^*|\le(k-1)B_2+k^3B_3<1+k\bigl(B_2-4(s-1)B_3-n(s-1)B_4\bigr)-\tbinom k2B_3\le M .
\]

\emph{Extremal families.} Suppose $|\cF|=M$. Then $|\cF^*|\ge M$, so $\cF^*$ is not in Case B, and Case A gives
$\cF\subseteq\cF^*\subseteq\cF_{s,k}(x,Y)$ with $|\cF_{s,k}(x,Y)|\le M=|\cF|$. Hence $\cF=\cF_{s,k}(x,Y)$. \qed

\section{Remarks}

\begin{proposition}\label{prop:sharp}
If $n\ge2sk-2s+2$, every $\cF_{s,k}(x,Y)$ is an intersecting non-star subfamily of $\cS$.
\end{proposition}
\begin{proof}
Members containing $x$ meet each other at $x$ and meet $Y$ by definition, so the family is intersecting. Let
$z\in\Z_n$; we find a member avoiding $z$. If $z\notin Y$, the member $Y$ avoids $z$. If $z\in Y$: since
$n\ge2sk-2s+2\ge3s-2$, Lemma~\ref{lem:arc} shows that at most two elements of $Y$ lie in $\Bo(x)$, so at least
$k-2\ge2$ elements of $Y$ are at distance at least $s$ from $x$; choose such a $y'\ne z$. Lemma~\ref{lem:greedy} with
$P=\{x,y'\}$, $X=\{z\}$ and $m=1$ gives $G\in\cS$ with $x,y'\in G$ and $z\notin G$, and $G\in\cF_{s,k}(x,Y)$.
\end{proof}

\begin{remark}
The hypothesis $k\ge4$ is used in Lemma~\ref{lem:pairs} (a triangle of three pairwise intersecting covers has fewer
than $k$ members) and for $B_4$. For $s=1$ every set is stable and Theorem~\ref{thm:main} is the Hilton--Milner
theorem for large $n$; note that for $s=1$ the bound cannot hold for all $n\ge k(2s-1)+1=k+1$, since for $n=k+2$ the
family of all $k$-subsets of $[k+2]$ is intersecting and non-star with $\binom{k+2}2>1+\binom{k+1}2=M$ members. For
$s\ge2$ the threshold $n\ge k(2s-1)+1$ suggested in~\cite{CPZ} remains open. The losses in our argument (the term
$k^3B_3$ in Lemma~\ref{lem:tree} and the stability corrections in Lemma~\ref{lem:pair}) are of order $n^{k-3}$ against
a gap of order $n^{k-2}$, which is why the proof needs $n$ of order $k^4+sk^3$.
\end{remark}

\begin{remark}[computations]
Exact computations (with an integer-programming solver) of the largest non-star intersecting family of $s$-stable
$k$-sets agree with $M$ for $(s,k)=(2,4)$ and $10\le n\le14$, for $(s,k)=(3,4)$ and $15\le n\le18$, and for
$(s,k)=(2,5)$ and $n\in\{12,13\}$; for instance $M=49$ for $(s,k,n)=(2,4,13)$. They are consistent with the suggested
threshold, but are not used in the proof.
\end{remark}

\begin{remark}[formal verification]
The statement ``for all $s\ge2$ and $k\ge4$ there is $N$ such that for all $n\ge N$ every non-star intersecting
family of $s$-stable $k$-subsets of $\Z_n$ has at most $\max_{\cG\in\cG_{s,k}}|\cG|$ members'' has been formalized and
proved in Lean~4 with Mathlib, using only the standard axioms, with the explicit threshold
$N=k\bigl(k^3+k(k+8s)+4sk^2\bigr)+(4s+1)k+k+8$. The characterization of the extremal families is not formalized. The
files are available at
\url{https://github.com/Javiops/conjeturas-resultados/tree/main/results/chen-parker-zerbib-stable-hilton-milner}.
\end{remark}

\section*{Acknowledgements}
The author thanks Shira Zerbib for correspondence about the conjecture and for the suggestion to write up this
result.

\section*{Declaration on the use of AI and formal verification}
The proof presented here was found, and the text of this paper was first drafted, by an AI system (Claude, developed
by Anthropic) running in a pipeline designed and operated by the author; in that pipeline the argument was also
examined by independent AI referee runs, and the key inequality~\eqref{eq:I} was tested with exact integer
arithmetic for $s,k\le14$. The asymptotic statement of Conjecture~\ref{conj:CPZ} (for $s\ge2$, $k\ge4$) was then
formalized and proved in Lean~4 with Mathlib: the statement was formalized twice independently, the two
formalizations were proved equivalent in Lean, and the proof uses only the standard axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The explicit threshold $N_0(s,k)$ and the characterization of
the extremal families in Theorem~\ref{thm:main} are not covered by the formal proof and rest on the written
argument. No AI system is an author of this paper. The author has checked the complete argument and takes full
responsibility for the content of the paper.

\end{document}